\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\Pb}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\En}{\mathcal E}
\newcommand{\lp}{\ln^+}
\DeclareMathOperator{\osc}{osc}

\title{Consensus Time of Edge Averaging with Heavy-Tailed Opinions\\ on Tori and Expanders}
\hypersetup{pdftitle={Consensus Time of Edge Averaging with Heavy-Tailed Opinions on Tori and Expanders},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Every vertex of a finite connected graph with $n$ vertices holds a number, its opinion. Every edge rings at rate $1$ and then replaces the opinions at its two ends by their average. Let $\tau_\eps$ be the first time at which all opinions lie within distance $\eps$ of each other, where the initial opinions are independent copies of a random variable $X$ with $\E|X|^p\le1$. On general graphs the largest possible order of $\E\tau_\eps$ is, up to logarithms, $n^2$ for $p=1$, $n^{3-p}$ for $1<p<2$ and $n^{2/p}$ for $p\ge2$, and it is attained on cycles. Sharp bounds for lattices of higher dimension and for expanders were stated as open. We show, for fixed $p$ and $\eps$:
\begin{itemize}[leftmargin=1.5em]
\item On the torus of dimension $d\ge2$ the largest order is $(n^{1/p}/\eps)^{2/d}$ for $p>1$, and $n^{2/d}\ln(2/\eps)$ for $p=1$, without further logarithms.
\item For a law of $X$ that does not depend on $n$ the order is always smaller than $n^{2/(dp)}$, and no better rate holds for all laws.
\item On expanders of bounded degree the largest order is $\ln n$ for every $p\ge1$.
\end{itemize}
\end{abstract}

\section{Introduction}
Let $G=(V,E)$ be a finite connected graph with $n$ vertices and $f_0:V\to\mathbb R$. Each edge has an independent Poisson clock of rate $1$. When the clock of $xy$ rings, $f(x)$ and $f(y)$ are replaced by their average. Put $\osc f=\max f-\min f$ and
\[
\tau_\eps=\inf\{t\ge0:\osc f_t\le\eps\},\qquad0<\eps\le1 .
\]
The opinions $f_0(v)$ are independent copies of a random variable $X$ with $\E|X|^p\le1$, $p\ge1$, and independent of the clocks. For bounded opinions $\E\tau_\eps$ is at most of order $\ln^2n$ on every graph \cite{EPP}. In \cite{Z} it is shown that, up to logarithms and for fixed $\eps$, $\E\tau_\eps$ is at most of order $n^2$ for $p=1$, $n^{3-p}$ for $1<p<2$ and $n^{2/p}$ for $p\ge2$ on every graph, and that these powers are attained on the cycle. Sharper bounds for specific graphs, including $d$-dimensional lattices and expanders, are stated there as open. We determine the order on tori of dimension $d\ge2$ and on expanders.

Let $G=(\Z/m)^d$ with $m\ge3$, so $n=m^d$.

\begin{theorem}\label{t1}
Let $d\ge2$ and $p>1$. There are $c=c(d)>0$, $C=C(d,p)$ and $n_0=n_0(d,p,\eps)$ such that on the torus with $n\ge n_0$
\[
c\,(n^{1/p}/\eps)^{2/d}\le\sup_X\E\tau_\eps\le C\,(n^{1/p}/\eps)^{2/d},
\]
where the supremum is over all laws with $\E|X|^p\le1$.
\end{theorem}

\begin{theorem}\label{t2}
Let $d\ge2$ and $p=1$. There are $c,C>0$ that depend on $d$ only such that for $n\ge n_0(d,\eps)$
\[
c\,n^{2/d}\ln(2/\eps)\le\sup_X\E\tau_\eps\le C\,n^{2/d}\ln(2/\eps).
\]
The upper bound holds for all $n$ and all random $f_0$, independent of the clocks, with $\E|f_0(v)|\le1$ for every $v$.
\end{theorem}

\begin{theorem}\label{t3}
Let $d\ge2$, $p\ge1$, $\eps\in(0,1]$, and consider one law of $X$ for all $n$.
\begin{enumerate}[(a)]
\item For every law with $\E|X|^p\le1$, $\E\tau_\eps=o(n^{2/(dp)})$.
\item For every $\eta>0$ there are a symmetric law with $\E|X|^p\le1$ and a constant $c>0$ such that for all large $n$
\[\E\tau_\eps\ge c\,n^{2/(dp)}(\ln n)^{-2(1+\eta)/(dp)}.\]
\item For every $\psi(n)\to0$ there is a symmetric law with $\E|X|^p\le1$ and $\E\tau_\eps\ge\psi(n)\,n^{2/(dp)}$ for infinitely many $n=m^d$.
\end{enumerate}
\end{theorem}
On the cycle a law that does not depend on $n$ and loses an arbitrarily small power of $n$ is given in \cite{Z}.

\begin{theorem}\label{t5}
Let $G$ have maximum degree at most $\Delta$, and let $\lambda$ be the spectral gap of $\frac12$ times the graph Laplacian. Let $p\ge1$.
\begin{enumerate}[(a)]
\item $\E\tau_\eps\le\frac2\lambda(\ln\frac n\eps+2)$ for every random $f_0$, independent of the clocks, with $\E|f_0(v)|\le1$ for every $v$.
\item If $X=\pm1$ with probability $\frac12$ each, then $\E\tau_\eps\ge\frac{\ln n}{8\Delta}$ for $n\ge n_0(\Delta)$.
\end{enumerate}
So on families of bounded degree with $\lambda$ bounded below the order of $\sup_X\E\tau_\eps$ is $\ln n$ for every $p$ and $\eps$.
\end{theorem}
Part (a) is a standard consequence of the spectral gap. Table~\ref{tab} compares the orders.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
Graph & $p=1$ & $1<p<2$ & $p\ge2$\\
\midrule
Cycle, and bound for all graphs \cite{Z} & $n^2$ & $n^{3-p}$ & $n^{2/p}$\\
Torus, $d\ge2$ & $n^{2/d}$ & $n^{2/(dp)}$ & $n^{2/(dp)}$\\
Expanders of bounded degree & $\ln n$ & $\ln n$ & $\ln n$\\
\bottomrule
\end{tabular}
\caption{Largest order of $\E\tau_\eps$ for fixed $\eps$. The first line holds up to logarithms.}\label{tab}
\end{table}

\paragraph{Idea.} One opinion of size $M$ has height about $M/t^{d/2}$ after time $t$ and delays consensus until a time of order $(M/\eps)^{2/d}$. The largest of $n$ opinions has size up to about $n^{1/p}$, which gives the lower bound. For the upper bound, opinions above a small multiple of $t^{d/2}$ are cut off at time $t$. The weights with which the initial opinions enter $f_t$ are then at most of order $t^{-d/2}$, so the remaining sums have small terms and a small variance, and Bennett's inequality applies. An opinion $M>n$ costs an additional time of order $n^{2/d}\ln(M/n)$. For $d\ge2$ such opinions are too rare to matter. On the cycle they are responsible for the order $n^{3-p}$.

\section{Notation and two facts}
Write $f_t=W_tf_0$, where $W_t$ is a product of averaging matrices and independent of $f_0$. The column $u$ of $W_t$ is the process started from $\one_u$, which we call the \emph{fragmentation} from $u$. By reversal of the rings in $[0,t]$, the row $v$ of $W_t$ has the law of the fragmentation from $v$ at time $t$. Let $J$ be the matrix with all entries $1$, $\En(h)=\sum_{xy\in E}(h(x)-h(y))^2$ and $Lh(x)=\frac12\sum_{y\sim x}(h(y)-h(x))$. Then $\langle-Lh,h\rangle=\frac12\En(h)$, and $\E W_t=e^{tL}$ is the kernel of the walk that crosses each edge at rate $\frac12$. A ring of $xy$ lowers $\|h\|_2^2$ by $\frac12(h(x)-h(y))^2$. Let $\lambda$ be the spectral gap of $-L$. On the torus $\lambda=1-\cos(2\pi/m)$, so $8/m^2\le\lambda\le2\pi^2/m^2$. Write $\lp x=\max(0,\ln x)$, and let $Q_t$ be the sum of squares of a fragmentation at time $t$.

\begin{lemma}\label{nash}
Let $\kappa=\frac14(1-e^{-1})$. On the torus of dimension $d\ge1$ there is $K=K(d)\ge8$ such that $\Pb(Q_t>Kt^{-d/2})\le e^{-\kappa t/2}$ for $0<t\le m^2$ and $\Pb(Q_t>K/n)\le e^{-\kappa t/2}$ for $t\ge m^2$.
\end{lemma}
\begin{proof}
Every set $S$ of at most $n/2$ vertices of the torus has at least $h_d|S|^{1-1/d}$ boundary edges, with $h_d>0$ \cite{BL}. By the co-area formula and the Cauchy-Schwarz inequality there is $a>0$, depending on $d$, such that $\En(g)\ge a\,r^{-2/d}\sum g^2$ for all functions $g$ that are nonzero at no more than $r\le n/2$ vertices.

Let $w$ be the state of the fragmentation, $q=\sum w^2\ge8/n$ and $g=(w-\frac q4)_+$. Since $\sum w=1$, $g$ is nonzero at fewer than $4/q\le n/2$ vertices, and $\sum g^2\ge q-\frac q2=\frac q2$. Let $\delta_e$ be the decrease of $q$ when $e$ rings. Then
\[
\sum_e\delta_e=\tfrac12\En(w)\ge\tfrac12\En(g)\ge\tfrac a4\,(q/4)^{2/d}q .
\]
Let $\Phi(q)=\frac1a\int_q^1(4/s)^{2/d}\frac{ds}s\le\frac d{2a}(4/q)^{2/d}$. A ring of $e$ raises $\Phi(q)$ by at least $x_e=\frac{\delta_e}{aq}(4/q)^{2/d}$, and $\sum_ex_e\ge\frac14$. As $1-e^{-x}\ge(1-e^{-1})\min(x,1)$, we get $\sum_e(1-e^{-x_e})\ge\kappa$. So $e^{\kappa t}e^{-\Phi(Q_t)}$, stopped when $Q<8/n$, is a supermartingale, and $\Pb(Q_t\ge8/n,\ \Phi(Q_t)\le\kappa t/2)\le e^{-\kappa t/2}$. If $Q_t\ge K_0t^{-d/2}$ with $K_0$ large, depending on $d$, then $\Phi(Q_t)\le\kappa t/2$. So $\Pb(Q_t\ge\max(8/n,K_0t^{-d/2}))\le e^{-\kappa t/2}$. The claim holds for $K>\max(8,K_0)$, as $1/n\le t^{-d/2}$ exactly if $t\le m^2$.
\end{proof}

\paragraph{Bennett's inequality.} Let $Y_i$ be independent and centred with $|Y_i|\le b$ and total variance at most $\mathcal V$. Then
\begin{equation}\label{ben}
\Pb\Bigl(\Bigl|\sum Y_i\Bigr|\ge x\Bigr)\le2\Bigl(\frac{e\mathcal V}{xb}\Bigr)^{x/b}.
\end{equation}

\section{Four lemmas}
\begin{lemma}\label{flat}
On the torus with $d\ge2$ let $C_1=2^{d/2}K$. Then $\Pb(\max_{v,u}W_t(v,u)>C_1t^{-d/2})\le2n\,e^{-\kappa t/4}$ for $0<t\le m^2$.
\end{lemma}
\begin{proof}
Write $W_t=W'W''$ with independent factors for two intervals of length $t/2$. By the Cauchy-Schwarz inequality $W_t(v,u)$ is at most the product of the norms of a row of $W'$ and a column of $W''$. These $2n$ vectors have the laws of fragmentations at time $t/2$. By Lemma~\ref{nash} their squared norms are at most $K(t/2)^{-d/2}$, except with probability $2ne^{-\kappa t/4}$.
\end{proof}

\begin{lemma}\label{l2}
On a finite connected graph let $S_t$ be the sum of $(h_t-\text{mean})^2$ for the process with a deterministic start $h_0$, and $\theta=\max(1,1/\lambda)$. Then $\Pb(S_t>e^{-t/(4\theta)}S_0)\le e^{-t/4}$.
\end{lemma}
\begin{proof}
A ring of $e=xy$ multiplies $S$ by $1-l_e$, where $l_e=(h(x)-h(y))^2/(2S)\in[0,1]$ and $\sum_el_e=\En(h)/(2S)\ge\lambda$. Since $(1-l)^\theta\le e^{-\theta l}$, the drift of $S^\theta$ is at most $-S^\theta\sum_e(1-e^{-\theta l_e})$. If some $\theta l_e\ge1$, the sum is at least $1-e^{-1}$. Otherwise it is at least $(1-e^{-1})\theta\lambda\ge1-e^{-1}$. So $\E S_t^\theta\le e^{-t/2}S_0^\theta$, and Markov's inequality gives the claim.
\end{proof}

\begin{lemma}\label{det}
On the torus with $d\ge2$ there is $C_2=C_2(d)$ such that $\E\tau_\eps\le C_2m^2(1+\lp(D/\eps))$ for every deterministic $f_0$, where $D=\|f_0\|_1/n$.
\end{lemma}
\begin{proof}
Let $s>0$ and $t=2(m^2+2s)$, and write $W_t=W'W''$ with independent factors for intervals of length $m^2+2s$. Then $W_t-\frac1nJ=(W'-\frac1nJ)(W''-\frac1nJ)$. Each row of $W'$ and each column of $W''$ has the law of a fragmentation. By Lemma~\ref{nash} at time $m^2+s$ and Lemma~\ref{l2} for the remaining time $s$, its squared distance to the constant $1/n$ is at most $\frac Kne^{-s/(4\theta)}$, except with probability $2e^{-\kappa s/2}$. So except with probability $4ne^{-\kappa s/2}$ all entries of $W_t-\frac1nJ$ are at most $\frac Kne^{-s/(4\theta)}$ in absolute value, and then $\osc f_t\le2KDe^{-s/(4\theta)}$. This is at most $\eps$ if $s\ge4\theta\lp(2KD/\eps)$. Let $s^*=\max(4\theta\lp(2KD/\eps),\frac4\kappa\ln n)$. For $s\ge s^*$ we have $ne^{-\kappa s/2}\le e^{-\kappa s/4}$. Integrating $\Pb(\tau_\eps>t)$ with $dt=4\,ds$ gives
\[
\E\tau_\eps\le2m^2+4s^*+16\int_0^\infty e^{-\kappa s/4}ds .
\]
Finally $\theta\le1+m^2/8$, $\ln n\le dm^2$ and $\lp(2KD/\eps)\le\ln(2K)+\lp(D/\eps)$.
\end{proof}

\begin{lemma}\label{tall}
Let $w_t$ be a fragmentation on the torus with $d\ge1$. There is $c_3=c_3(d)\in(0,1]$ such that for $M>0$ and $1\le t<c_3\min(M/\eps,n)^{2/d}$ we have $\Pb(M\osc w_t>\eps)\ge\frac34$.
\end{lemma}
\begin{proof}
The walk with kernel $\E w_t$, lifted to $\Z^d$, has mean squared displacement $dt$. So the mass $A$ of $w_t$ outside the ball of radius $r=\sqrt{8dt}$ has $\E A\le\frac18$, and $\Pb(A\ge\frac12)\le\frac14$. The ball has at most $(3r)^d=(72dt)^{d/2}$ points. So with probability at least $\frac34$ we have $\max w_t\ge\beta t^{-d/2}$ with $\beta=\frac12(72d)^{-d/2}$. Put $c_3=(\beta/2)^{2/d}$. As $t<c_3n^{2/d}$, $\beta t^{-d/2}>2/n$, while $\min w_t\le1/n$. So $\osc w_t\ge\frac\beta2t^{-d/2}$, and $M\frac\beta2t^{-d/2}>\eps$ since $t<c_3(M/\eps)^{2/d}$.
\end{proof}

\section{Lower bounds on the torus}
\begin{lemma}\label{low}
Let $X$ be symmetric, $d\ge1$ and $R=\max_v|f_0(v)|$. Then $\E\tau_\eps\ge\frac38\bigl(c_3\,\E\min(R/\eps,n)^{2/d}-1\bigr)$ on the torus.
\end{lemma}
\begin{proof}
Write $f_0(v)=\xi_v|f_0(v)|$ with fair signs $\xi_v$ that are independent of each other, of the moduli and of the clocks. Let $u$ be the first vertex in a fixed order with $|f_0(u)|=R$. It depends on the moduli only. Put $a_t=f_0(u)w_t$, where $w_t$ is the column $u$ of $W_t$, and $b_t=f_t-a_t$. Given the moduli, $(a_t,b_t)$ and $(-a_t,b_t)$ have the same law. Since $2\osc a_t\le\osc(a_t+b_t)+\osc(a_t-b_t)$, one of the two terms is at least $\osc a_t$, and they have the same conditional law. By Lemma~\ref{tall}, $\Pb(\osc f_t>\eps\mid\text{moduli})\ge\frac38$ for $1\le t<t^*=c_3\min(R/\eps,n)^{2/d}$. As $\osc f_t$ does not increase, $\E[\tau_\eps\mid\text{moduli}]\ge\frac38t^*$ if $t^*>1$, and in any case it is at least $\frac38(t^*-1)$.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{t1}]
Let $X=\pm n^{1/p}$ with probability $\frac1{2n}$ each and $X=0$ otherwise. Then $\E|X|^p=1$, and $R=n^{1/p}$ with probability at least $1-e^{-1}$. For large $n$ we have $n^{1/p}/\eps\le n$, and Lemma~\ref{low} gives the bound.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{t2}]
Take the same law with $p=1$. Lemma~\ref{low} gives the order $n^{2/d}$, which is enough for $\eps>\frac1{16}$. Let $\eps\le\frac1{16}$ and $m^2\ge12\pi^2/\eps$. With probability $(1-\frac1n)^{n-1}\ge e^{-1}$ exactly one opinion is nonzero, and we condition on $f_0=\pm n\one_u$. Let $\phi(x)=e^{2\pi ix_1/m}$, so $L\phi=-\lambda\phi$, and $N_s=e^{\lambda s}\langle f_s,\phi\rangle$ is a martingale with $|N_0|=n$. A ring of $xy$ changes $\langle f,\phi\rangle$ by $-\frac12(f(x)-f(y))(\phi(x)-\phi(y))$, and $|\phi(x)-\phi(y)|\le2\pi/m$. So
\[
\E|N_t-N_0|^2\le\frac{\pi^2}{m^2}\int_0^te^{2\lambda s}\,\E\En(f_s)\,ds .
\]
For $S_s=\sum(f_s-\text{mean})^2$ we have $\frac d{ds}\E S_s=-\frac12\E\En(f_s)\le-\lambda\E S_s$ and $S_0\le n^2$. Integration by parts bounds the integral by $2S_0+4\lambda\int_0^te^{2\lambda s}\E S_s\,ds\le2n^2+4n^2e^{\lambda t}\le6n^2e^{\lambda t}$. By Chebyshev's inequality $\Pb(|N_t-N_0|\ge\frac n2)\le24\pi^2e^{\lambda t}/m^2$. Choose $t$ with $e^{\lambda t}=\frac1{4\eps}$. Then this probability is at most $6\pi^2/(\eps m^2)\le\frac12$, and otherwise $|\langle f_t,\phi\rangle|\ge\frac n2e^{-\lambda t}=2\eps n$. Since $\sum\phi=0$, we have $|\langle f_t,\phi\rangle|\le\frac n2\osc f_t$, so $\osc f_t\ge4\eps$. Hence $\E\tau_\eps\ge\frac1{2e\lambda}\ln\frac1{4\eps}\ge\frac{m^2}{8e\pi^2}\ln\frac1\eps$.
\end{proof}

\section{Upper bounds on the torus}
\begin{proof}[Proof of the upper bound in Theorem~\ref{t2}]
Apply Lemma~\ref{det} given $f_0$. Here $\E D\le1$ and $\E\lp(D/\eps)\le\ln\frac1\eps+\E\lp D\le\ln\frac1\eps+1$.
\end{proof}

\begin{lemma}\label{up}
Let $d\ge2$ and $p>1$. There is $C_4=C_4(d,p)$ such that $\E\tau_\eps\le(C_4/\eps)^{2/d}\,\E R^{2/d}+o(n^{2/(dp)})$ as $n\to\infty$, uniformly over all laws with $\E|X|^p\le1$, for fixed $\eps,d,p$.
\end{lemma}
As $2/d\le1<p$, Jensen's inequality gives $\E R^{2/d}\le(\E R^p)^{2/(dp)}\le n^{2/(dp)}$. So the upper bound in Theorem~\ref{t1} follows.
\begin{proof}
Let $\alpha=\frac1{dp}$, $q=\min(1,p-1)$, $N=\frac{12}{\alpha dq}$ and $\delta=\frac\eps{4C_1N}\le1$. Let $n^\alpha\le t\le m^2$ and $k=\delta t^{d/2}$.

\emph{Truncation.} Let $Y_u=f_0(u)\one(|f_0(u)|\le k)$. If $R\le k$, then $f_t(v)=\sum_uW_t(v,u)Y_u$. Given the clocks and $\max W_t\le C_1t^{-d/2}$, the sum $\sum_uW_t(v,u)(Y_u-\E Y_u)$ has independent centred terms, bounded by $b=2C_1\delta=\frac\eps{2N}$, with variance at most $\max W_t\cdot\E Y^2\le\mathcal V=C_1t^{-dq/2}$. Indeed $\E Y^2\le k^{2-p}\le t^{d(2-p)/2}$ for $p<2$ and $\E Y^2\le1$ for $p\ge2$. Use \eqref{ben} with $x=\eps/2$, so $x/b=N$. If all $n$ centred sums are below $\eps/2$ in absolute value, then $\osc f_t\le\eps$, since $\E Y_u$ does not depend on $u$. With Lemma~\ref{flat},
\begin{equation}\label{tail}
\Pb(\tau_\eps>t)\le\Pb(R>\delta t^{d/2})+2ne^{-\kappa t/4}+2n\Bigl(\frac{4eNC_1}{\eps^2}\Bigr)^Nt^{-dqN/2},
\end{equation}
and $t^{-dqN/2}\le n^{-6}$. So the last two terms together are at most $n^{-4}$ for large $n$.

\emph{Times up to $m^2$.} Since $\int_0^\infty\Pb(R>\delta t^{d/2})\,dt=\E(R/\delta)^{2/d}$, we get $\E\min(\tau_\eps,m^2)\le n^\alpha+(4C_1N/\eps)^{2/d}\E R^{2/d}+m^2n^{-4}$, and $n^\alpha=o(n^{2/(dp)})$.

\emph{Times after $m^2$.} Let $H=\{\tau_\eps>m^2\}$. By \eqref{tail} at $t=m^2$ we have $\Pb(H)\le y=\delta^{-p}n^{1-p}+n^{-4}$. Restart at time $m^2$ and apply Lemma~\ref{det}. As $\|f_{m^2}\|_1\le\|f_0\|_1=nD$,
\[
\E(\tau_\eps-m^2)^+\le C_2m^2\,\E\bigl[(1+\ln\tfrac1\eps+\ln(1+D))\one_H\bigr]\le C_2m^2\,\Pb(H)\bigl(1+\ln\tfrac1\eps+\ln(1+1/\Pb(H))\bigr),
\]
by Jensen's inequality and $\E[D\mid H]\le1/\Pb(H)$. The right side increases in $\Pb(H)$, so it is $O(n^{2/d}(n^{1-p}+n^{-4})\ln n)$. This is $o(n^{2/(dp)})$, because $2/d\le1$ and
\[
\frac2{dp}-\Bigl(\frac2d+1-p\Bigr)=(p-1)\Bigl(1-\frac2{dp}\Bigr)>0\qquad\text{for }p>1,\ d\ge2.\qedhere
\]
\end{proof}

\section{One law for all \texorpdfstring{$n$}{n}}
\begin{proof}[Proof of Theorem~\ref{t3}]
(a) Let $p>1$. For $A>0$ we have $\E R^p\le A^p+n\E[|X|^p\one(|X|>A)]$, so $\E R^p=o(n)$ and $\E R^{2/d}\le(\E R^p)^{2/(dp)}=o(n^{2/(dp)})$. Use Lemma~\ref{up}.

Let $p=1$, $\gamma\in(0,1)$ and $A\ge1$ with $\E[|X|\one(|X|>A)]\le\gamma$. Split $f_0=f'+f''$ at $|f_0|\le A$ and run both parts with the same clocks. Then $\tau_\eps(f)\le\tau_{\eps/2}(f')+\tau_{\eps/2}(f'')$. Since $|f'/A|\le1$, Theorem~\ref{t1} with $p=2$ gives $\E\tau_{\eps/2}(f')=O(n^{1/d})=o(n^{2/d})$. Let $D''=\|f''\|_1/n$, so $\E D''\le\gamma$, and $\tau''=\tau_{\eps/2}(f'')$. If $\max W_t\le C_1t^{-d/2}$, then $\osc f''_t\le2C_1t^{-d/2}nD''$. So for $t\le m^2$
\[
\Pb(\tau''>t)\le\Pb(4C_1nD''/\eps>t^{d/2})+\min(1,2ne^{-\kappa t/4}),
\]
and $\E\min(\tau'',m^2)\le(4C_1\gamma/\eps)^{2/d}n^{2/d}+O(\ln n)$, as $2/d\le1$. Also $\Pb(\tau''>m^2)\le y=4C_1\gamma/\eps+o(1/n)$, and as in the proof of Lemma~\ref{up}, $\E(\tau''-m^2)^+\le C_2m^2y(1+\ln\frac2\eps+\ln(1+\frac1y))$. So $\limsup n^{-2/d}\E\tau_\eps$ is at most a function of $\gamma$ that tends to $0$ with $\gamma$.

(b) Let $X$ be symmetric with $\Pb(|X|>x)=\min(1,c_0x^{-p}(\ln(e+x))^{-1-\eta})$. For small $c_0>0$ we have $\E|X|^p\le1$. There is $x_n\ge c\,n^{1/p}(\ln n)^{-(1+\eta)/p}$ with $n\Pb(|X|>x_n)=1$, so $R>x_n$ with probability at least $1-e^{-1}$. For large $n$, $\min(x_n/\eps,n)\ge x_n$, and Lemma~\ref{low} gives the claim.

(c) We may assume $\psi(n)\ge1/\ln n$. Let $\psi'=\psi^{d/4}$. Choose $n_1<n_2<\dots$ of the form $m^d$ with $\sum1/n_k\le1$ and $\sum\psi'(n_k)^p\le1$. Let $X=\pm x_k$ with probability $\frac1{2n_k}$ each, $x_k=\psi'(n_k)n_k^{1/p}$, and $X=0$ otherwise. Then $\E|X|^p=\sum\psi'(n_k)^p\le1$. For $n=n_k$ we have $R\ge x_k$ with probability at least $1-e^{-1}$, and $x_k\le n_k$ for large $k$. Lemma~\ref{low} gives a lower bound of order $\psi'(n_k)^{2/d}n_k^{2/(dp)}=\psi(n_k)^{1/2}n_k^{2/(dp)}$, which exceeds $\psi(n_k)n_k^{2/(dp)}$ for large $k$.
\end{proof}

\section{Expanders}
\begin{proof}[Proof of Theorem~\ref{t5}]
(a) Given $f_0$ let $S_t=\sum(f_t-\text{mean})^2$. Then $\frac d{dt}\E S_t\le-\lambda\E S_t$, $S_0\le\|f_0\|_1^2=n^2D^2$ and $(\osc f_t)^2\le2S_t$. So $\Pb(\tau_\eps>t\mid f_0)\le\min(1,\frac{2n^2D^2}{\eps^2}e^{-\lambda t})$, and
\[
\E[\tau_\eps\mid f_0]\le\tfrac1\lambda\Bigl(1+\lp\tfrac{2n^2D^2}{\eps^2}\Bigr)\le\tfrac1\lambda\bigl(1+\ln2+2\ln\tfrac n\eps+2\lp D\bigr).
\]
Use $\E\lp D\le\E D/e\le1/e$.

(b) Let $t=\frac{\ln n}{4\Delta}$. There is an independent set $I$ with $|I|\ge\frac n{\Delta+1}$. The events that no edge at $v$ rings up to time $t$, $v\in I$, are independent of each other and of $f_0$, with probability at least $e^{-\Delta t}=n^{-1/4}$ each. So except with probability $2\exp(-\frac{n^{3/4}}{2(\Delta+1)})\le\frac12$, for large $n$, there are vertices in $I$ that have kept the opinion $1$ and others that have kept $-1$. Then $\osc f_t=2>\eps$, and $\E\tau_\eps\ge\frac t2$.
\end{proof}

\section*{Scope}
The constants in the upper bound of Theorem~\ref{t1} grow as $p\to1$ and as $p\to\infty$. Ranges in which $\eps$ tends to $0$ together with $n$ are not treated on the torus. Scripts with numerical checks of the inequalities, and simulations on small graphs, are available at \url{https://github.com/ssenge/LAIF/tree/main/laif/edge-averaging-heavy-tails}.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}